\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,margin=1.02in,top=.92in,bottom=.98in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Finite Private Sampling Is Undecidable},pdfauthor={Guy Zyskind}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\pa}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}

\newcommand{\LL}{\mathcal L}

\newcommand{\mass}{\operatorname{mass}}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\gap}{\operatorname{gap}}
\newcommand{\reg}{\mathbf b}

\title{\bfseries\fontsize{17}{20}\selectfont Finite Private Sampling Is Undecidable}
\author{Guy Zyskind\\[-1pt]\normalsize University of Miami\\[-1pt]
\normalsize\href{mailto:guyzyskind@miami.edu}{\texttt{guyzyskind@miami.edu}}}
\date{}
\IfFileExists{lmmi5.pfb}{}{\DeclareMathSizes{10}{10}{7}{6}\DeclareMathSizes{10.95}{10.95}{8}{6}\DeclareMathSizes{9}{9}{7}{6}}
\DeclareMathSizes{17}{14}{10.95}{9}
\begin{document}
\pagenumbering{roman}
\maketitle
\thispagestyle{plain}
\vspace{0.25em}
\begingroup
\renewenvironment{abstract}{\begin{center}\bfseries Abstract\end{center}
  \begin{list}{}{\setlength{\leftmargin}{1.1em}\setlength{\rightmargin}{1.1em}
                 \setlength{\listparindent}{1.3em}\setlength{\parsep}{0pt}}
  \item\relax}{\end{list}}
\begin{abstract}
Two parties receive private inputs and must sample the same output
without learning anything else about each other's input. Given a
rational table of output probabilities, can they do so with some
finite worst-case communication bound? The problem is decidable for
each prescribed bound. We prove that the existential problem is
undecidable, even with 68 and 13 inputs, 15,180 output labels and
strictly positive rank-one output matrices. A reduction from the
four-pair Post correspondence problem first encodes a matching word
by a finite sequence of convex splits. Two auxiliary branches then
enforce a prescribed distribution of the leaves without knowing a
matching word. The same construction gives a fixed finite rational
set whose separately convex hull has a countably infinite intersection
with a polynomial curve. Thus this hull need not be semialgebraic.
\end{abstract}
\endgroup
\clearpage
\section*{Statement on AI Use}
\pdfbookmark[1]{Statement on AI Use}{ai-use}
Guy Zyskind directed the investigation of effective criteria for
private computation. He asked for a comparison with the closest
decision theorems and selected the finite communication question
for a separate proof and formal verification after work on
almost-sure termination.

OpenAI's Codex developed the reduction from word matching, the
separately convex invariant and the construction prescribing the
terminal probabilities. Codex agents independently checked the
argument, simplified the invariant and formalized the reduction
and the protocol model in Lean. Codex wrote the manuscript and
compared it with the published results. The formal proof uses
the earlier Lean developments by Halava and by Halava and Salo.

\clearpage
\pagenumbering{arabic}
\section{Introduction}

A table $T(i,j,z)$ tells Alice and Bob the probability of the common
output $z$ on inputs $i$ and $j$. They have independent private
randomness and communicate over a noiseless channel. Each party must
be able to simulate its entire view given just its own input and the
common output. We ask whether there exists a perfectly private
protocol whose number of communicated bits is bounded on every run.
The bound may depend on the table.

Basu, Khorasgani, Maji and Nguyen~\cite{BKMN22} decide the problem
given a bound on bits or rounds. Enumerating bounds consequently
finds a protocol whenever one exists. The missing step is to know
when to stop looking. We show that no algorithm can always do this.

\begin{theorem}\label{thm:main}
There is no algorithm deciding whether a rational common-output table
has a perfectly private protocol of some finite worst-case bit cost.
This holds even for $68$ Alice inputs, $13$ Bob inputs and $15{,}180$
outputs, under the promise that each matrix $T(\cdot,\cdot,z)$ has
rank one and every entry is positive. In the reduction, positive
instances have protocols with rational transition probabilities.
Negative instances exclude arbitrary real transition probabilities.
\end{theorem}

The table has fixed size. All unbounded information in an instance
lies in the numerators and denominators of its entries. In particular
there can be no computable upper bound, as a function of the input
description length, on the least communication cost among feasible
instances. Such a bound would give a decision procedure by
\cite{BKMN22}.

\pa{The geometric question}
For $K\subset\R^a\times\R^b$, let $\LL(K)$ be the smallest set
containing $K$ that is convex in either coordinate with the other
held fixed. We take ordinary finite convex combinations throughout.
A point is in $\LL(K)$ precisely when it is the root of a finite tree
with leaves in $K$, each split preserving the mean of one coordinate
and holding the other fixed. Indeed, such roots include $K$ and are
closed under both operations. We refer to $\LL(K)$ as the separately
convex hull. It is the lamination hull for the two coordinate
subspaces.

\begin{theorem}\label{thm:geo}
For $216$ rational pairs in $\R^{66}\times\R^{11}$, membership of
the origin in their separately convex hull is undecidable. Moreover,
there is one fixed set of at most $216$ such pairs whose separately
convex hull is not semialgebraic.
\end{theorem}

\pa{Prior work}
Aumann and Hart~\cite{AH} developed the connection between
bi-martingales and separate convexity. Data and
Prabhakaran~\cite{DP} studied the common-output question for
restricted alphabets and round counts. The finite-stage geometric
characterization in~\cite{BKMN22} explains why a specified bound is
tractable in the sense of decidability.

Theorem~1 and Corollary~1 of the FOCS announcement~\cite{BKMN25}
state a membership procedure for two blocks of arbitrary dimensions
and a decision procedure for secure computation with finite
communication. The authors subsequently corrected the geometric
claim~\cite[Remark 1.27 and footnote 1]{BKMN26}. Theorem~2 of
that paper treats directions $U+W_i$ in a direct sum with
$\dim W_i=1$ for every $i$. It leaves open the effect of removing
this condition. Theorem~\ref{thm:geo} gives a negative answer
already for $U=0$ and two summands. Theorem~\ref{thm:main}
addresses the separate question about prescribed probabilities.
Undecidability of unrestricted hull membership alone would not
suffice for it.

\pa{Proof outline}
A word in the Post correspondence problem makes two strings.
We encode both strings as fractions and retain their second moments.
A linear functional then detects a match by the vanishing of a
square. We build a finite graph of coordinate blocks in which
successive convex splits implement prepending any one tile.
An invariant prevents other splits from creating a spurious match.

This construction determines which leaves are available. A sampling
table also specifies how often every output must occur. A matching
word could be arbitrarily long, so the distribution of leaves in its
tree is unknown when we construct the table. We give a special leaf
positive probability to force use of the original tree. Two other
branches absorb the discrepancy between the unknown distribution
and an explicitly computable signed distribution. Finally we use
likelihood ratios to convert the prescribed splits to messages.

\section{Private sampling and prescribed splits}\label{sec:protocol}

A protocol is a finite rooted tree. At an internal node the speaker
chooses a child using its own input, the history and private randomness.
Terminals have common output labels. The view of a party includes
its input, private randomness, messages and output. For every input
pair, its joint law with the output must agree with that obtained
by sampling $z$ from $T(i,j,\cdot)$ and applying a fixed simulator to
its own input and $z$. This is exact passive privacy.
There is no setup or bound on local sampling precision.

Bounded bit communication gives a finite tree and conversely we can
serialize each finite set of children. We use public stopping. Even if
the outputs are computed privately, the tapes consistent with a
transcript form a rectangle for each input pair. Under independent
full-support input priors, the two input--tape pairs remain independent
conditional on a transcript. Agreement almost surely of two independent
outputs forces both to equal a single label. Unreachable leaves can
be removed.

\pa{Likelihoods}
For a fixed transcript prefix the probability of reaching it is
$f(i)g(j)$, the product of the two local consistency probabilities.
At a leaf $t$ with label $z$, simulation of each party's transcript
implies
\[
 f_t(i)g_t(j)=A_t(i)T(i,j,z)=B_t(j)T(i,j,z).
\]
If $T$ is strictly positive, $A_t(i)=B_t(j)$ is a single constant
$c_t$. Thus every reachable leaf has positive probability at every
input pair. So does every ancestor. Conversely the identity
$f_t(i)g_t(j)=c_t T(i,j,z)$ suffices when the output law is $T$.
Given $z$, choose $t$ with probabilities $c_t$ over leaves with
that label. They sum to one. Given its own input and $t$ a party can
sample its local tape conditioned on consistency with $t$. The
rectangle factorization proves the joint view identity.

\pa{Prescribed trees}
For pairs $(x_z,y_z)$ indexed by $z$ in a finite label set, write
$(a,b;p)$ for the requirement of a split tree at $(a,b)$ with
leaf probabilities $p_z$. Equivalently attach the unit vector
$\delta_z$ to each leaf and average these vectors at every node.
Different labels may have identical pairs. With $[x]=(1,x)$, every
such tree satisfies
\begin{equation}\label{eq:mom}
 \sum_z p_z [x_z]\otimes[y_z]=[a]\otimes[b].
\end{equation}
This follows by induction since the tensor is affine in the
coordinate being split.

\begin{lemma}\label{lem:table}
Given rational data satisfying \eqref{eq:mom} with $p_z>0$,
there is an effective, strictly positive rational table with rank-one
output matrices that admits a finite private protocol exactly when
$(a,b;p)$ has a prescribed tree. The input counts are one more than
the two coordinate dimensions.
\end{lemma}
\begin{proof}
Introduce a reference input $*$ on both sides. For the first
coordinate take
\[
 F_v(*)=1,\qquad F_v(i)=1+\eps(v_i-a_i),\qquad
 \eps=\left(4+\sum_{z,i}|(x_z)_i-a_i|\right)^{-1}.
\]
Define $G_w$ analogously with $b,y_z$ and its own scale. Both maps
are affine and injective, and positive on the respective terminal
convex hulls. Put
\begin{equation}\label{eq:table}
 T(i,j,z)=p_z F_{x_z}(i)G_{y_z}(j).
\end{equation}
Equation~\eqref{eq:mom} gives row sum $F_a(i)G_b(j)=1$.

Given the tree, at a first-coordinate split $v=\sum_\ell w_\ell v_\ell$
Alice sends $\ell$ with probability $w_\ell F_{v_\ell}(i)/F_v(i)$.
The probabilities sum to one. Bob uses the corresponding rule for
$G$. Multiplication along a path telescopes. A leaf of tree mass
$r_t$ and label $z$ has probability $r_t F_{x_z}(i)G_{y_z}(j)$.
Summing over leaves gives \eqref{eq:table} and the privacy identity
holds with $c_t=r_t/p_z$.

Conversely normalize the likelihood factors at each reachable prefix
by dividing each by its value on $*$. At a leaf the two factors must
then be $F_{x_z},G_{y_z}$, by evaluating the privacy identity at
$(i,*)$, $(*,j)$ and $(*,*)$. At an Alice node the Bob factor stays
fixed and the normalized Alice factor is the mean of the child factors,
with weights equal to the conditional child probabilities on $(*,*)$.
The analogous identity holds at Bob nodes. The affine inverses recover
the required splits. The root factors are constant one and the output
law on $(*,*)$ is $p$.
\end{proof}

\section{Encoding a matching word}\label{sec:graph}

An instance $P$ consists of four pairs of binary words $(u_l,v_l)$.
The question is whether some nonempty sequence of tile indices gives
equal concatenations in the two components, allowing repetitions.
Halava and Salo~\cite[Theorem 1]{HS} prove that this problem is
undecidable.

Write $c(w)$ for the base-four fraction obtained by replacing bits
$0,1$ by digits $1,2$, respectively. Put $c(\emptyset)=0$.
The first digit is determined by the fraction, and zero characterizes
the empty word. Thus the code is injective. Prepending $u$ acts by
$t\mapsto c(u)+4^{-|u|}t$. Use the probability vector
\[
 \reg(s,t)=\tfrac16(s,t,s^2,st,t^2,6-s-t-s^2-st-t^2).
\]
For a tile sequence $w$ let $b_w$ be this vector for its two
concatenations. On the coordinates of $\reg$ the functional
$\gap(b)=b_3+b_5-2b_4$ equals $(s-t)^2/6$. Prepending tile $l$
acts by an invertible rational linear map $P_l$ preserving the
coordinate sum. Indeed the six coordinates are an invertible linear
change from $1,s,t,s^2,st,t^2$, and the two affine substitutions are
invertible. We only use positivity on the encoded words.

\pa{Vertices and edges}
Use ordinary vertices $0,p,h,j_l,j'_l$ for $1\le l\le4$, with
$0,p,h$ shared, and one entrance $e$. The ordinary arrows are
\[
 0\longrightarrow j_l\longrightarrow h\longrightarrow 0,
 \qquad p\longrightarrow j'_l\longrightarrow 0.
\]
The arrow $h\to0$ occurs once. Add $e\to p$. Assign the map
$P_{ik}=P_l$ to $0\to j_l$ and $p\to j'_l$, and the identity to
other ordinary arrows. Write $M_{ik}=P_{ik}^{-1}$.
The closed outgoing neighborhoods of any two distinct vertices
intersect in at most one vertex. The same holds for the closed
incoming neighborhoods. For example the only closed outgoing
neighborhoods with more than two vertices are those of $0$ and $p$,
which are disjoint. Every other such neighborhood is the pair of
endpoints of an arrow whose source has one successor. Inspection of
the displayed arrows and $e\to p$ proves the assertion. Equivalently
the incidence matrix of closed neighborhoods has no all-one
$2\times2$ submatrix, a condition unchanged by transposition.

\pa{Terminals}
The first coordinate has a six-dimensional block for each vertex,
the entrance block restricted to multiples of the first basis vector.
Write $E_i b$ for insertion of $b$ in block $i$, $\eta_i$ for a
vertex basis vector in the second coordinate and $f_a$ for a register
basis vector. The sum in each coordinate is one. Set
$S_i(b)=(E_i b,\eta_i)$ and $Y_{ik}=2\eta_i-\eta_k$.
For every ordinary arrow $i\to k$ include the twelve pairs
\begin{equation}\label{eq:edges}
 (2E_i f_a-E_k M_{ik} f_a,\eta_i),\qquad
 (E_k f_a,Y_{ik}),\qquad 1\le a\le6.
\end{equation}
For $e\to p$ use the six second pairs and five pairs
$(2E_e f_1-E_p b,\eta_e)$ with $b$ ranging over
\[
 f_1,\quad f_2,\quad f_6,\quad
 (2f_3+f_4)/3,\quad (2f_5+f_4)/3 .
\]
Their register vectors have gap zero. Finally include
$S_0(b_{\emptyset})$. This gives $17\cdot12+11+1=216$
labels. Deleting the entrance block and entrance vertex coordinate
is an affine isomorphism on the indicated sum-one spaces. It leaves
$66$ and $11$ coordinates and sends the query $S_e(f_1)$ to $(0,0)$.

\begin{lemma}\label{lem:yes}
The hull contains $S_0(b_w)$ for every sequence $w$ and
$S_p(b_w)$ for every nonempty $w$. A match gives the query by
rational splits.
\end{lemma}
\begin{proof}
Suppose $S_k(M_{ik}b)$ is available and both $b$ and $M_{ik}b$
are probability vectors. Mix the second terminals
in~\eqref{eq:edges} with weights $M_{ik}b$. Their mean and
$S_k(M_{ik}b)$ have midpoint $(E_kM_{ik}b,\eta_i)$.
Mix the first terminals with weights $b$ and take a second midpoint
to obtain $S_i(b)$. Running a cycle backwards prepends the chosen
tile at $0$. Running the path from $p$ backwards prepends one tile
to an arbitrary sequence. This proves both assertions about $w$.

If the common code is $s$, the five entrance registers average to
$\reg(s,s)$ with weights $s/6,s/6,\reg(s,s)_6,s^2/4,s^2/4$.
The same two midpoint operations at the entrance give the query.
All these operations preserve rationality.
\end{proof}

\section{Excluding spurious matches}\label{sec:invariant}

An edge can produce a point in the desired direction. The difficulty
is that a tree may mix leaves from many edges in any order. We give a
separately convex set containing all the terminals on a negative
instance, with no point above the required first coordinate.

Let $D_i$ be the cone of finite nonnegative combinations of $b_w$.
Use every word at ordinary vertices except $p$, only nonempty words
at $p$, and set $D_e=\{0\}$. We have
\[
 P_{ik}D_k\subseteq D_i\quad (i\to k\text{ ordinary}).
\]
On a negative instance every nonzero element of $D_p$ has strictly
positive gap. Finiteness of the combinations is essential here.
For a register $b$ write $\mass(b)=\sum_a b_a$ and call a register
of mass one normalized, allowing signed entries. Write $i\sim k$
when $i=k$ or $i\to k$.

At second coordinate $\eta_i$ allow a convex set $C_i$ of first
coordinates. It is generated by the first terminals of arrows leaving
$i$, including the five at the entrance, and the points $E_k b$ with
$i\sim k$, $b\in D_k$ and $\mass(b)=1$.

\begin{lemma}\label{lem:pure}
On a negative instance, a normalized $E_k b$ lies in $C_i$ exactly
when $i\sim k$ and $b\in D_k$.
\end{lemma}
\begin{proof}
The reverse inclusion is part of the definition. All generators
are supported on the closed outgoing neighborhood of $i$, so
$i\sim k$ is necessary. If $k\ne i$, block $i$ has mass zero.
Every first terminal contributes two units of mass to that block
and every own-block generator contributes one. Thus only successor
generators occur. Since these have mass one in their respective
blocks, only those at $k$ can occur.

For $k=i\ne e$, apply the linear map
\[
 x\longmapsto x_i+2\sum_{i\to j}P_{ij}x_j.
\]
It annihilates every first terminal at $i$ and sends every other
generator into $D_i$. It fixes the register of an own-block point,
so $b\in D_i$. At $i=e$ the gap in block $p$ is zero for the
five first terminals and strictly positive for each successor
generator. An own-block point would have gap zero in block $p$
and therefore mass two in block $e$, a contradiction.
\end{proof}

For a vertex $k$, let $A_k$ be the affine space of second coordinates
of sum one supported on $\{i:i\sim k\}$. Define
\begin{align*}
 \mathcal B={}&\bigcup_i C_i\times\{\eta_i\}\\
 &{}\cup\{(E_k b,y):\mass(b)=1,\ y\in A_k,\
                 y_k=-1\ \text{or}\ b\in D_k\}.
\end{align*}
In the second line $k$ ranges over all vertices and all preceding
conditions apply to both alternatives. The slice $y_k=-1$ admits
the second terminals of~\eqref{eq:edges} even for basis registers
outside $D_k$.

\begin{lemma}\label{lem:safe}
On a negative instance $\mathcal B$ is separately convex, contains
all terminals and contains no pair with first coordinate $E_e f_1$.
\end{lemma}
\begin{proof}
The halt and the two types of terminals belong by construction.
At a first coordinate with at least two nonzero blocks, the
neighborhood intersection property allows at most one $C_i$,
so the second-coordinate fiber is empty or a singleton. At a
normalized pure first coordinate $E_k b$, Lemma~\ref{lem:pure}
shows that the fiber is $A_k$ if $b\in D_k$ and
$A_k\cap\{y_k=-1\}$ otherwise. Both are convex. For $k=e$ the
second set is empty since $A_e=\{\eta_e\}$. This proves the exclusion.

At $y=\eta_i$ the first-coordinate fiber equals $C_i$ because
the extra pure points are already generators. For $y$ of sum one
with at least two nonzero entries, at most one $A_k$ applies by
the incoming neighborhood property. In that case the permitted
registers are either all normalized registers or the normalized
section of $D_k$. These are convex. The other fibers are empty.
\end{proof}

Deleting the entrance coordinates transports this invariant affinely
to the stated dimensions. In particular on negative instances no
point with first coordinate zero lies in the hull. Together with
Lemma~\ref{lem:yes} this proves the undecidability assertion of
Theorem~\ref{thm:geo}.

\pa{A single nonsemialgebraic hull}
Take all tiles equal to the one-letter pair $(0,1)$ in bits. There
is no nonempty match. At vertex $0$ consider the polynomial curve
$S_0(\reg(t,2t))$, with the entrance coordinates deleted. Its
intersection parameters are precisely
\begin{equation}\label{eq:slice}
 t=q_n=\frac{1-4^{-n}}{3},\qquad n=0,1,\ldots .
\end{equation}
Indeed the codes of the two strings after $n$ steps are $q_n,2q_n$.
Lemma~\ref{lem:yes} gives all these points. Conversely
Lemmas~\ref{lem:pure} and~\ref{lem:safe} force $\reg(t,2t)$ to be
a normalized element of $D_0$. Apply
$b\mapsto 6b_3-12t b_1+t^2\mass(b)$. Its value is zero at the
query and $(q_n-t)^2$ on the generators. Some generator has positive
weight, so $t=q_n$. This strictly increasing sequence is infinite
and contains no interval. A polynomial inverse image of a
semialgebraic set on the line is a finite union of points and
intervals, since finitely many univariate polynomials have constant
sign between their roots after zero polynomials are discarded.
This proves Theorem~\ref{thm:geo}.

\section{Prescribing the terminal probabilities}\label{sec:weights}

Write $(x_i,y_i)$ for the projected terminals. Our construction
will use a signed vector $w$ of total mass one satisfying
\begin{equation}\label{eq:signed}
 \sum_i w_i[x_i]\otimes[y_i]=[0]\otimes[0].
\end{equation}
It must be computable even on negative instances. We first arrange
this with three extra labels.

\begin{lemma}\label{lem:pad}
There is an effective enlargement by three pairs preserving positive
instances and the exclusion of every point with first coordinate zero
on negative instances. The enlarged list has a rational solution
of~\eqref{eq:signed}.
\end{lemma}
\begin{proof}
Choose $A=4+\sum_{i,j}|(x_i)_j|$ and likewise $B'$ for $y$.
For $r=1,2,3$ add $(rA\one,rB'\one)$ with signed weights $3,-3,1$,
respectively. Use zero weights on the old list. The weights evaluate
every quadratic polynomial in $r$ at zero, proving~\eqref{eq:signed}.
On a negative instance intersect the old invariant with the product
of the coordinate half-spaces $x_j<A$, $y_k<B'$. It still contains
the old list. Each added pair shares neither coordinate with this
intersection or with another added pair. Their union with the
intersection is therefore separately convex and retains the exclusion.
\end{proof}

\pa{A label that forces the original query}
Let $m=219$ and $a=66$ be the enlarged list length and first
dimension. Adjoin one coordinate at the front on each side, writing
$\hat x=(0,x)$ and $\hat y=(0,y)$. Keep the $m$ original labels
at their embedded positions. Add a distinguished label $\tau$ at
$(0,(1,0))$. Put $v_*=(1/2,0)$. For any mass vector $q$ of
a tree at $(0,0)$, the point $(0,v_*)$ has a tree with law
\[
 H(q)_i=q_i/2,\qquad H(q)_\tau=1/2 .
\]
Take the midpoint with $\tau$ in the second coordinate. We extend
$H$ by zero on subsequent labels. Equation~\eqref{eq:signed} also
gives the mixed moment of $(0,v_*)$ for the signed law $H(w)$.

\pa{Auxiliary labels}
In the first augmented space take the $a+2$ vertices consisting of
$(-2,0)$ and its translates by each positive coordinate unit vector.
Index them by $s$, write them $v_s$, put $\rho=1/(a+2)$ and let
$\bar v=\sum_s\rho v_s$. The affine coordinates $c_{is}$ of
$\hat x_i$ in this basis are
\[
 \left(-1-\sum_j (x_i)_j,\;2,\;(x_i)_1,\ldots,(x_i)_a\right).
\]
Set $\gamma=1/(4m)$, $b_i=\hat y_i$, and
\[
 b_*=\left(\frac23,-\frac{\gamma}{3/4}\sum_i y_i\right).
\]
Thus the distribution of mass $\gamma$ on each $b_i$ and $3/4$
on $b_*$ has mean $v_*$. Add a separate label at each
$(v_s,b_i)$ and $(v_s,b_*)$. Even coincident pairs retain separate
labels.

\pa{The prescribed law}
Choose the rational parameters
\begin{align*}
 B&=4+\sum_{i,j}|(x_i)_j|,& M&=(a+2)B,\\
 \beta&=\frac{\rho}{4M},& \alpha&=\frac{\gamma\beta}{32M^2}.
\end{align*}
Define a law $L$ on the labels by
\begin{align}
 L_i&=\gamma\beta/2,& L_\tau&=0,\nonumber\\
 L_{s,i}&=\gamma(2\rho-\beta c_{is})/2,&
 L_{s,*}&=3\rho/4.\label{eq:L}
\end{align}
The target root and target weights are
\begin{equation}\label{eq:target}
 ((1-\alpha)\bar v,v_*),\qquad
 p=\alpha H(w)+(1-\alpha)L.
\end{equation}
All coordinates and weights are computable from the instance.

\begin{lemma}\label{lem:adjust}
Let $D$ be a vector on the $m$ original labels satisfying
\[
 \sum_i D_i[x_i]\otimes[y_i]=0,\qquad |D_i|\le\gamma\beta/2 .
\]
Then $(\bar v,v_*)$ has a tree with law $L+D/2$, extending $D$
by zero on all new labels.
\end{lemma}
\begin{proof}
Take two trees of equal probability at the same root. Identical
child points are allowed. First split the second coordinate according
to the law on $b_i,b_*$ above. At $b_*$ use the uniform first-coordinate
mixture on the $v_s$. At $b_i$ put mass
$t_i=\beta+D_i/\gamma$ at $\hat x_i$ and mass
$\rho-t_i c_{is}$ at $v_s$. Affine coordinates give sum one and
mean $\bar v$.

In the other tree first split the first coordinate uniformly over
$v_s$. At $v_s$ put second-coordinate mass $3/4$ at $b_*$ and
$\gamma+D_i c_{is}/\rho$ at $b_i$. These have sum one and mean
$v_*$ since $\sum_i D_i c_{is}[y_i]=0$ by affinity.
All splits are nonnegative. Indeed $|c_{is}|\le M$,
$\beta/2\le t_i\le3\beta/2$, and
$|D_i c_{is}/\rho|\le\gamma/8$.

After averaging the two trees, original label $i$ gains $D_i/2$.
At $(v_s,b_i)$ the two changes are $-D_i c_{is}$ and $D_i c_{is}$
before averaging. They cancel separately at each label. The remaining
masses are exactly~\eqref{eq:L}.
\end{proof}

\begin{lemma}\label{lem:equiv}
The weights in~\eqref{eq:target} are strictly positive and satisfy
the mixed moment identity at the stated root on every instance.
They are realized by a prescribed tree exactly on positive instances.
\end{lemma}
\begin{proof}
The preceding lemma with $D=0$ realizes $L$. The signed law $H(w)$
has the required moment at $(0,v_*)$. Combining the two identities
with common second coordinate gives the asserted moment. Since
$|w_i|\le B$ and $\alpha(B+1)\le\gamma\beta/8$, the terms
$(1-\alpha)L_i$ dominate any negative contribution from
$\alpha H(w)_i$. The label $\tau$ has mass $\alpha/2$ and the
remaining labels are positive by $|\beta c_{is}|\le\rho/4$.

On a positive instance let $q$ be the law of the original tree,
giving the three isolated labels mass zero. Take
\[
 D_i=\frac{\alpha(w_i-q_i)}{1-\alpha}.
\]
The mixed moment of $D$ vanishes by~\eqref{eq:signed}
and~\eqref{eq:mom}. Its coordinates have absolute value at most
$\gamma\beta/2$, since $\alpha<1/2$ and $q_i\in[0,1]$.
Mix the tree of law $H(q)$ with the tree of
Lemma~\ref{lem:adjust} with probabilities $\alpha,1-\alpha$.
Their second coordinates agree and the resulting law is $p$.

On a negative instance let $\mathcal B'$ be the invariant from
Lemma~\ref{lem:pad}. All labels except $\tau$ belong to
\begin{align*}
 \mathcal G={}&\{((r,x),(s,y)):r<0,\ s\le 2/3\}\\
 &{}\cup\{((0,x),(0,y)):(x,y)\in\mathcal B'\}.
\end{align*}
This is separately convex. For fixed first coordinate only one
piece can apply. For fixed second coordinate, a strict mixture using
the first piece retains strictly negative first entry and satisfies
the upper bound on $s$. No member shares either coordinate with
$\tau$, by the zero-first-coordinate exclusion and the upper bound
on $s$. After pruning zero weights, every subtree therefore either
uses only $\tau$ or has no occurrence of $\tau$ and has root in
$\mathcal G$. This follows inductively since the two kinds cannot
be children of the same split. The prescribed positive mass of
$\tau$ is strictly less than one, a contradiction.
\end{proof}

\section{The decision problem}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Map the four pairs of words to~\eqref{eq:target} and apply
Lemma~\ref{lem:table}. Lemma~\ref{lem:equiv} proves both implications.
The two coordinate augmentations give $66+2$ and $11+2$ inputs.
There are
\[
 219+1+68(219+1)=15{,}180
\]
labels. All arithmetic in the reduction uses finite rational
operations with computable indices, including the inverse prepend maps.
All splits in the constructive direction are rational. A decision
algorithm even on this promise would decide four-pair correspondence.
\end{proof}

\pa{Finite rounds with countable messages}
Allowing countable alphabets at a bounded number of rounds leaves
the answer unchanged on these tables. A reachable prefix has
positive reference probability, and normalizing as in
Lemma~\ref{lem:table} now gives countable averages. At each node
retain the two normalized coordinates and the conditional vector
of leaf-label probabilities. They lie in a bounded finite-dimensional
set by backward induction. The mean of a countable probability law
on a bounded set lies in the ordinary convex hull of its support
points of positive mass. Indeed, work in their affine span. A proper
supporting hyperplane of the closed convex hull through the mean
would have to contain every point of positive mass, contradicting
the choice of span. The relative interior of the closed hull lies
in the convex hull, as one sees by approximating the vertices of a
small simplex around the mean. Retain a finite mixture with the same
mean and repeat at the chosen children. Bounded depth makes the
result finite.

\pa{Scope of the decision result}
The feasible tables can be enumerated by testing successive bit
bounds. For fixed bit cost there are finitely many binary protocol
trees. Their message probabilities, the output equations and the
simulation equations form finite systems of polynomial equalities
and inequalities over the reals. This is another way to see why
the finite-stage search works here. The reduction concerns the
union of those stages. An almost-surely terminating protocol can
have unbounded depth, and statistical privacy admits an additional
limit. The strict gap argument at $p$ does not give a uniform
separation from either limit.

\section{Conclusion and Open Questions}
The existence of a finite private protocol is undecidable even for
strictly positive tables of fixed dimensions. The obstruction comes
from the number of successive coordinate splits rather than the
number of possible inputs or outputs.

How small can the two input alphabets and the common output alphabet
be while retaining undecidability? In the geometric problem, what
is the first pair of block dimensions for which a finite rational
configuration can have a nonsemialgebraic separately convex hull?

\appendix
\section{Formal verification}\label{app:lean}

The accompanying Lean 4 development proves
\texttt{finite\_private\_sampling\_undecidable}. Its input is a
fixed-length vector of triples of naturals, each read as
$(u-v)/(w+1)$. The predicate to be decided need only be correct
on valid tables, where validity requires positivity, row sums one
and vanishing $2\times2$ minors for each label. The conclusion rules
out a total computable predicate on these encodings.

Within \texttt{Finite29}, \texttt{Graph.yes} and \texttt{Graph.no}
give the construction and the separating invariant.
\texttt{Slice.not\_semialgebraic} excludes any finite Boolean test of
multivariate polynomial signs on the fixed example.
\texttt{Reserve.yes} and \texttt{Reserve.no} handle prescribed laws,
using \texttt{Pad.signed} for the auxiliary signed moment.
\texttt{Protocol.equivalence} checks the likelihood calculation.
\texttt{Views.tapes\_iff} relates it to deterministic contingent plans
with independent finite tapes of arbitrary real laws and simulation
of the tape, transcript and output. \texttt{Reduction.valid},
\texttt{Reduction.tapes\_iff} and \texttt{Reduction.encode} establish
the promise, equivalence and primitive recursive encoding.
\texttt{Reduction.impossible} takes undecidability of four-pair
correspondence as a hypothesis. The separate module
\texttt{Source} supplies it from
\texttt{PCP4.no\_computable\_promise\_solver}~\cite{HS,PCP},
using the earlier machine simulation~\cite{H}. The final module
applies the reduction to this theorem.

In the formal model the tree is finite and has public leaf labels.
For fixed finite inputs and a finite tree, even an infinite random
tape induces a law on the finite set of contingent plans. Conditioning
on a plan recovers the original tape locally. This observation,
serialization, the rationality of the constructed splits, the extension
to countable messages and the discussion of finite-stage decision
procedures are paper arguments.

\end{document}